\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Uniform all-index Steklov comparison for unweighted manifold discretizations},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Steklov eigenvalues, graph discretization, bounded geometry, min--max principle}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[All-index Steklov comparison]{Uniform all-index Steklov comparison for unweighted manifold discretizations}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\begin{document}
\begin{abstract}
For unweighted coarse discretizations of compact manifolds with a product boundary collar and prescribed Ricci and injectivity-radius bounds, we prove \(c h\,\sigma_k(\Omega)\le \sigma_k(\Gamma,B)\le C h\,\sigma_k(\Omega)\) for every \(1\le k\le |B|-1\). The constants depend only on the geometric bounds, uniformly in the mesh \(h\), the index and the discretization. This gives the index-independent comparison asked for by Colbois, Girouard, Gordon and Sher; the exponent of \(h\) is sharp.
\end{abstract}
\maketitle

\section{Introduction}
The Steklov spectrum describes the response of a domain to boundary data. For a smooth compact Riemannian manifold \(\Omega\) with boundary \(\Sigma\), the Dirichlet-to-Neumann operator sends a boundary function to the outward normal derivative of its harmonic extension. In contrast with the Dirichlet and Neumann spectra of the Laplacian, its spectral geometry reflects both the bulk harmonic energy and the boundary measure. Since the original Steklov problem, this distinction has led to questions about spectral asymptotics, eigenvalue bounds, and geometric determination; see the survey of Girouard and Polterovich \cite{GP} and the more recent account \cite{CGGS}.

Discretization offers a way to compare this analytic boundary response with the Dirichlet-to-Neumann operator of a finite network, obtained by harmonic elimination of the interior vertices. Unlike weighted approximations designed for spectral convergence as the mesh tends to zero, a coarse unweighted graph retains only adjacency and the specified boundary vertex set. The natural question in that setting is whether the geometric spectral comparison remains valid throughout the discrete spectrum, as opposed to only for a fixed number of low eigenvalues. This distinction is particularly relevant when the number of boundary vertices increases as the mesh decreases.

Colbois, Girouard and Raveendran \cite[Theorem~3, Propositions~28 and 30]{CGR} compare the Steklov spectrum of a compact manifold with that of its unweighted coarse discretization at a fixed mesh. Their inequality includes a loss depending on the spectral index in one direction. The survey \cite[Section~6.1, equations~(6.2)--(6.3) and Open Question~6.2]{CGGS} asks for an index-independent comparison. The upper ratio displayed in that question is already the upper side of (6.3); the remaining comparison is the lower bound independent of the index. We establish both inequalities uniformly in the index and the mesh, with sharp linear mesh scaling. Audet-Beaumont \cite{AB} studies convergence for weighted proximity discretizations with energy corrections and different traces and resolution conditions. Theorem~\ref{thm:main} treats the original unweighted graph with counting measure on its boundary. The common scaling \(h\) reflects the difference between the discrete bulk-energy normalization \(h^{n-2}\) and the boundary-mass normalization \(h^{n-1}\). To obtain constants that remain uniform at large indices, we control the trace error on complete trial subspaces and combine an energy--mass comparison with a uniform upper bound on the rescaled discrete eigenvalues. The lower estimate uses a local extension preserving boundary mass, so the resulting bounds apply to every admissible discretization, including its highest boundary index.

Write $n=d+1$. Fix $\kappa\ge0$ and $r_0\in(0,1)$ and let $\Omega$ be a compact connected smooth Riemannian $n$-manifold with nonempty smooth boundary $\Sigma$, possibly disconnected. We assume the class of \cite{CGGS}: an isometric product collar $[0,1]\times\Sigma$ with boundary $t=0$, Ricci curvature at least $-d\kappa$ on $\Omega$ and $-(d-1)\kappa$ on $\Sigma$, injectivity radius greater than $r_0$ at points of $\Omega$ of distance greater than one from $\Sigma$, and intrinsic injectivity radius greater than $r_0$ on $\Sigma$. We take $d\ge1$ in the main argument and verify the one-dimensional interval case separately in Section~\ref{sec:variants}.

Fix $h\in(0,r_0/4)$. Choose a maximal $h$-separated set $B$ for the intrinsic boundary metric, and a maximal $h$-separated interior set $I$ in $\Omega_{4h}=\Omega\setminus([0,4h)\times\Sigma)$, containing the collar copies $b'=(4h,b)$ for each $b\in B$. Distinct vertices in $B\cup I$ are joined if their ambient distance in $\Omega$ is less than $3h$, and the edges $bb'$ are also added. Edges are unweighted and counted once. We call such a construction admissible: the copy \(B'=\{(4h,b):b\in B\}\) must itself be \(h\)-separated in \(\Omega_{4h}\), so it extends to a maximal \(h\)-separated net \(I\). This holds automatically for \(h\le1/9\): any path between distinct copies remaining in the product collar has length at least the separation of their boundary coordinates; a path leaving the collar has length at least \(2(1-4h)\ge h\). For larger meshes the theorem ranges over all discretizations satisfying the stipulated inclusion \(B'\subset I\), exactly as in \cite[Section~6.1]{CGGS}. The literal open-collar convention, allowing additional level-zero vertices in \(I\), is treated in Section~\ref{sec:variants}.

The graph Rayleigh quotient is
\[ \mathcal R_{\Gamma,B}(a)=\frac{\sum_{vw\in E(\Gamma)}|a(v)-a(w)|^2}{\sum_{b\in B}|a(b)|^2}. \]
Both variational problems use the \((k+1)\)-dimensional min--max principle; in the continuum the quotient is the energy divided by the squared boundary trace norm on \(H^1(\Omega)\). We index both spectra from zero. The zero eigenvalue is simple on connected objects, with constant eigenfunctions; graph connectivity is established in Lemma~\ref{lem:path}.
\begin{theorem}\label{thm:main}
There exist constants $c,C>0$ depending only on $d,\kappa,r_0$ such that for every admissible $\Omega$, $h$ and discretization $(\Gamma,B)$,
\[
 c h\,\sigma_k(\Omega)\le\sigma_k(\Gamma,B)\le C h\,\sigma_k(\Omega),
 \qquad 1\le k\le |B|-1.
\]
Both estimates hold simultaneously, including the highest admissible index. The exponent $1$ on $h$ is sharp in a uniform two-sided estimate. When $|B|=1$, the indicated index range is empty.
\end{theorem}
Section~\ref{sec:local} establishes the uniform geometric estimates and a perturbed min--max lemma on entire trial subspaces. Sections~\ref{sec:sample} and \ref{sec:extend} prove the two inequalities by sampling and extension. Section~\ref{sec:variants} treats the collar convention and sharp mesh scaling.

\section{Uniform local geometry and a comparison principle}\label{sec:local}
Let $X$ be the double of $\Omega$ along $\Sigma$. It is a smooth closed manifold because the metric is a product on the collar, and its Ricci lower bound is inherited. The fold onto one copy is 1-Lipschitz since it is isometric on each copy and may be applied piecewise to curves. Thus distances between two points of the same copy of $\Omega$ agree with their distances in $X$.

For each fixed positive $R_0$ we have uniform local volume bounds
\begin{equation}\label{eq:volume}
 |B_X(x,r)|\asymp_{R_0} r^n,\qquad
 |B_\Sigma(b,r)|\asymp_{R_0} r^{n-1}\qquad(0<r\le R_0).
\end{equation}
The upper bounds follow directly from Bishop--Gromov comparison. For lower bounds on $\Sigma$, the injectivity-radius assumption and the local lower-volume estimate of Croke \cite[Proposition~14]{Croke} give a uniform positive volume at a fixed sufficiently small multiple of $r_0$. For points \(x\in X\) with \(\operatorname{dist}_X(x,\Sigma)>2\), a fixed ball of radius $r_0/8$ has the stated injectivity lower bound throughout the neighborhood needed for the same estimate: points there lie at distance greater than one from the boundary, and geodesics of length below $r_0$ cannot cross the seam. Thus its volume has a positive lower bound. If \(\operatorname{dist}_X(x,\Sigma)\le2\), choose a closest seam point \(b\). In the doubled product collar \([-1,1]\times\Sigma\), the block \([-1/2,1/2]\times B_\Sigma(b,1/2)\) is contained in \(B_X(x,3)\), since the distance from \(x\) to \((t,y)\) is at most \(2+\sqrt{t^2+d_\Sigma(b,y)^2}<3\). The boundary volume estimate gives a uniform lower bound for this block. Bishop--Gromov transfers the fixed-radius lower bounds to smaller radii with constant times $r^n$; for larger radii up to $R_0$ use monotonicity. The same reasoning applies on each boundary component.

We will also use a local Poincar\'e inequality
\begin{equation}\label{eq:PI}
 \int_{B_X(x,r)}|u-u_{B_X(x,r)}|^2
 \le C_{R_0}r^2\int_{B_X(x,3r)}|du|^2\qquad(0<r\le R_0).
\end{equation}
For smooth \(u\) and almost every pair \(y,z\in B=B_X(x,r)\), the Cauchy--Schwarz inequality along the unique minimizing geodesic gives $|u(y)-u(z)|^2\le2r\int_{[y,z]}|du|^2$. For fixed $y$ use geodesic polar coordinates centered at $y$ for $z$ and integrate first the path portion with distance $s\in[l/2,l]$ from $y$, where the endpoint distance $l\le2r$. Before the cut locus and for $s\le l\le2s$, the Ricci lower bound gives a uniform Jacobian comparison $J(l,\vartheta)\le C_{R_0}J(s,\vartheta)$. On exchanging the two radial integrals, the allowed endpoint radii for each $s$ have total length at most $2r$. The resulting integral is at most $C_{R_0}r\int_{B_X(x,3r)}|du|^2$, because the path stays within distance $2r$ of $y\in B$. The first path half is the same after interchanging $y,z$. Integrate over both endpoints and divide by $2|B|$ using the double-integral variance identity. This gives \eqref{eq:PI}; smooth approximation extends it to $H^1$.

The boundary net is separated in ambient distance as well: any curve of length less than $h$ joining boundary points stays inside the product collar and cannot connect distinct boundary components, and projection to its boundary coordinate does not increase length. Interior separation also holds in ambient distance: the map pushing each $t<4h$ to $4h$ in the product collar and fixing the exterior is 1-Lipschitz. Thus intrinsic distances in $\Omega_{4h}$ agree with the ambient distances of its points. By \eqref{eq:volume} and packing the disjoint radius-$h/3$ balls in each separated family, every ball of any fixed multiple of $h$ contains only a bounded number of vertices, counting $B,I$ as two separate families if needed. This proves the uniform degree bound and the uniform overlap bound for fixed-multiple balls about vertices. The sampling balls below have radii at most $18h<9r_0/2$; the extension uses only fixed multiples of $h$ determined by the short-path lemma.

\begin{lemma}[Perturbed min--max comparison]\label{lem:compare} Suppose two nonnegative energies $E,q$ and semidefinite masses $M,m$ have variational values $\sigma_k,\nu_k$ defined by the $(k+1)$-dimensional infimum of the Rayleigh supremum, with infinite quotient at nonzero vectors of zero mass. Suppose a linear map $P$ satisfies, for all inputs,
\[
 q(Pu)\le C_1E(u),\qquad M(u)\le C_2m(Pu)+C_3 hE(u),\qquad \nu_k\le C_4/h .
\]
Then
\begin{equation}\label{eq:compare}
 \nu_k\le(C_1C_2+C_3C_4)\sigma_k.
\end{equation}
\end{lemma}
\begin{proof} On a $(k+1)$-dimensional trial space with quotient at most $\sigma$, if $C_3h\sigma<1$, the mass relation gives $C_2m(Pu)\ge(1-C_3h\sigma)M(u)$ and therefore injectivity and
$(1-C_3h\sigma)\nu_k\le C_1C_2\sigma$. Move the term involving $\nu_k$ to the right and use its upper bound $C_4/h$. If $C_3h\sigma\ge1$, the trivial bound $\nu_k\le C_4/h\le C_3C_4\sigma$ suffices. Taking the infimum over the trial subspaces yields \eqref{eq:compare}.
\end{proof}

\section{Sampling from continuum to graph}\label{sec:sample}
\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
Use the scaled forms
\[
\begin{aligned} E(u)&=\int_\Omega|du|^2,& M(u)&=\int_\Sigma|\operatorname{Tr}u|^2,\\
q_h(a)&=h^{n-2}\sum_{vw\in E(\Gamma)}|a(v)-a(w)|^2,&m_h(a)&=h^{n-1}\sum_{b\in B}|a(b)|^2.\end{aligned}
\]
Their variational values are $\sigma_k(\Omega)$ and $\nu_k=\sigma_k(\Gamma,B)/h$. A nonzero vector of zero mass has Rayleigh quotient \(+\infty\).

Given $u\in H^1(\Omega)$, let $\widetilde u$ be its even extension to the double, which belongs to $H^1(X)$ with twice the energy of $u$. Define the linear map $P$ on all graph vertices by
\[
 Pu(v)=(\widetilde u)_{B_X(v,h)}.
\]
For an edge $vw$ the endpoints are at distance at most $4h$, including the designated collar edges. Their two averaging balls lie in $B_X(v,6h)$. Subtracting the average on this larger ball and using Cauchy--Schwarz with the small-ball volume lower bound and \eqref{eq:PI} gives
\begin{align*}
 |Pu(v)-Pu(w)|^2
 &\le C h^{-n}\int_{B_X(v,6h)}
    |\widetilde u-\widetilde u_{B_X(v,6h)}|^2\\
 &\le C h^{2-n}\int_{B_X(v,18h)}|d\widetilde u|^2 .
\end{align*}
The first inequality bounds each of the two small-ball average differences by its averaged squared deviation from the large-ball average; both denominators are bounded below by $ch^n$. Multiplying by $h^{n-2}$ and summing over edges, the degree and overlap bounds show
\begin{equation}\label{eq:sampleE}
 q_h(Pu)\le C_1 E(u).
\end{equation}

To compare traces, let $U_b=B_\Sigma(b,h)$. For almost every $y\in U_b$ and $0<t<h$, the fundamental theorem along the normal line gives
$|u(y,0)-Pu(b)|^2\le2|u(y,t)-Pu(b)|^2+2t\int_0^t|\partial_tu(y,s)|^2\,ds$. Integrate $t$ divided by $h$ and then $y$:
\[
 \int_{U_b}|\operatorname{Tr}u-Pu(b)|^2
 \le \frac2h\int_{U_b\times[0,h]}|u-Pu(b)|^2
     +h\int_{U_b\times[0,h]}|\partial_tu|^2 .
\]
Here \(\frac2h\int_0^h t\,dt=h\). For general \(H^1\) functions the estimate follows by trace approximation or the almost everywhere one-dimensional Sobolev representative. The column lies in $B_X(b,2h)$. To bound the squared-deviation term on it, subtract the average on $B_X(b,2h)$; the difference of averages with $Pu(b)$ has square bounded by its variance on that large ball divided by $|B_X(b,h)|$. Use \eqref{eq:volume} to compare volumes and \eqref{eq:PI} to conclude that the whole right side is at most
$Ch\int_{B_X(b,6h)}|d\widetilde u|^2$. The boundary net covers $\Sigma$ up to measure zero by its radius-$h$ balls: maximal separation covers by the closed balls, and the boundary spheres have zero volume. The latter fact follows from polar coordinates (and in dimension zero the balls consist of the points). For each such ball,
\[
 \int_{U_b}|\operatorname{Tr}u|^2
 \le2\int_{U_b}|\operatorname{Tr}u-Pu(b)|^2+2|U_b||Pu(b)|^2.
\]
Sum and use the overlap bounds and $|U_b|\le Ch^{n-1}$ to get
\begin{equation}\label{eq:sampleM}
 M(u)\le C_2m_h(Pu)+C_3 hE(u).
\end{equation}

On the graph, extend arbitrary boundary data by zero in the interior. This is a $|B|$-dimensional trial space with quotient at most $C_4/h$ since, with \(\Delta\) the maximum degree, \(\sum_{vw\in E(\Gamma)}|a(v)-a(w)|^2\le2\Delta\sum_{b\in B}|a(b)|^2\). Hence $\nu_k\le C_4/h$ for all the stated indices. Applying \eqref{eq:compare} to \eqref{eq:sampleE} and \eqref{eq:sampleM} gives
\[
 \sigma_k(\Gamma,B)/h=\nu_k\le(C_1C_2+C_3C_4)\sigma_k(\Omega).
\]
\end{proof}

\section{Extension from the graph to the continuum}\label{sec:extend}
\begin{lemma}[Short path comparison]\label{lem:path} For fixed \(K>0\), vertices \(v,w\) with \(d_\Omega(v,w)\le Kh\) are joined by a graph path of at most \(C_K\) edges in \(B_\Omega(v,C_Kh)\). The graph is connected. \end{lemma}
\begin{proof} Move each boundary endpoint along its designated edge to its interior copy (leave interior vertices unchanged). Apply the collar retraction to a shortest path: it joins the moved endpoints in $\Omega_{4h}$ without increasing length. If using an approximate minimizing path its length can be taken at most $(K+1)h$. Divide it into pieces of length at most $h/2$, and for each interior division point select an interior net vertex within distance $h$ by maximality. Keep the original moved endpoints at the two extremes. Consecutive selected vertices have distance at most $5h/2<3h$, and are therefore adjacent unless equal. Removing repeated vertices gives a graph path of bounded length (depending on $K$), all within distance $O_K(h)$ of $v$. Include the designated boundary edges at the beginning and end when appropriate. This also gives connectedness of the graph, by the same construction along any finite length interior path. The interior retraction of the whole connected manifold shows the interior truncated region is connected.
\end{proof}
\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]

Every point of $\Omega$ is within $3h$ of a graph vertex: in $\Omega_{4h}$ use the interior net, and in the product band choose the nearer of $t=0$ and $t=4h$, then move tangentially to a boundary net point or its copy. The normal distance is at most $2h$ and the tangential distance at most $h$. Define a Lipschitz partition of unity
\[
 \eta_v(x)=(1-d_\Omega(x,v)/(5h))_+,\qquad
 \phi_v=\eta_v/\sum_w\eta_w,\qquad F_0(x)=\sum_v\phi_v(x)a(v).
\]
The denominator is at least $2/5$ by coverage, the number of active terms is uniformly bounded by packing, and distance functions are 1-Lipschitz. The product and quotient rules at almost every point therefore give $|d\phi_v|\le C/h$.

For each $b\in B$ choose a Lipschitz cutoff $\chi_b$ equal to one at distance at most $h/8$ from $b$, zero at distance at least $h/4$, and linear between these radii. Their supports are disjoint by ambient separation of $B$. The following defines a linear extension into $H^1(\Omega)$:
\[
 Sa=F_0+\sum_{b\in B}\chi_b(a(b)-F_0).
\]
Its trace on the boundary ball $B_\Sigma(b,h/8)$ is identically $a(b)$, because ambient distance there is no greater than intrinsic boundary distance. The balls are disjoint, so by \eqref{eq:volume}
\begin{equation}\label{eq:extensionM}
 M(Sa)\ge c_5 h^{n-1}\sum_{b\in B}|a(b)|^2=c_5m_h(a).
\end{equation}

For the energy bound, at almost every $x$ use $\sum_v d\phi_v=0$ to write $dF_0(x)$ in terms of differences from any active vertex's value. There are a bounded number of terms, each derivative at most $C/h$. Where a boundary correction is active, differentiate it:
$d[\chi_b(a(b)-F_0)]=(a(b)-F_0)d\chi_b-\chi_b dF_0$. The first factor difference is a convex combination of $a(b)-a(v)$ over active vertices, and $|d\chi_b|\le C/h$. All pairs of vertices involved are within a fixed multiple of $h$ from each other and from $x$. By the short-path comparison, each squared value difference is bounded by the path length times the sum of squared edge increments along a path in a ball $B_\Omega(x,K_0h)$ for a uniform $K_0$. Thus pointwise
\[
 |dSa(x)|^2\le Ch^{-2}
       \sum_{vw\in E(\Gamma):\ v,w\in B_\Omega(x,K_0h)}
                    |a(v)-a(w)|^2 .
\]
For each edge the set of such $x$ lies within a radius-$K_0h$ ball about either endpoint, of measure at most $Ch^n$ by comparison with the double. Integrate and exchange the finite sum to get
\begin{equation}\label{eq:extensionE}
 E(Sa)\le C_6 h^{n-2}\sum_{vw\in E(\Gamma)}|a(v)-a(w)|^2
       =C_6q_h(a).
\end{equation}
For each $(k+1)$-dimensional graph low-spectral trial space the graph mass is positive definite: for example choose discrete harmonic extensions of eigenvectors of its boundary Dirichlet-to-Neumann operator, or take any space with finite Rayleigh supremum. By \eqref{eq:extensionM} the extension map is injective there, and \eqref{eq:extensionE} bounds its Rayleigh supremum by $C_6/c_5$ times the graph supremum. The min--max principle therefore gives
\[
 \sigma_k(\Omega)\le (C_6/c_5)\nu_k
 = (C_6/c_5)\sigma_k(\Gamma,B)/h.
\]
\end{proof}

\section{The open-band convention and sharp mesh power}\label{sec:variants}
The interior separated set in \cite{CGR} is taken outside the entire half-open collar from the boundary up to $4h$. In the literal expression $\Omega\setminus((0,4h)\times\Sigma)$ in \cite{CGGS}, additional points of its interior net may lie at level zero. Identify vertices of \(I\) coinciding with points of \(B\) with the corresponding boundary vertices, deleting self-loops and duplicate edges. Use \(B\) for the boundary mass. The remaining vertices at distance at least $4h$ form a maximal interior net there: a zero-level point cannot obstruct a new point at distance at least $4h$ from the boundary because their ambient distance is at least $4h>h$. All vertices remain a union of a bounded number of separated families. The sampling argument therefore continues unchanged for the full graph (all edges still have lengths at most $4h$). For the extension, simply use the subgraph with $B$ and vertices at distance at least $4h$. It supplies all the paths and covering properties and its energy sum is at most that of the full graph; its boundary mass is the same. Hence the extension bounds hold for full-graph inputs restricted to that subgraph. Additional zero-level vertices are within distance at most $h$ of some boundary net point on the same component, and thus joined to it, so connectedness is preserved. This proves the theorem for the literal variant as well.

In dimension one, let \(\Omega=[0,L]\), \(L\ge2\), so \(B=\{0,L\}\). The continuum eigenvalue is \(2/L\) by linear harmonic extension. For an admissible graph, consecutive sorted interior net points have gaps at most \(2h\) by maximality and the endpoint copies are joined by designated edges to \(B\). The resulting path has \(O(L/h)\) edges by separation. Cauchy--Schwarz along this path for boundary values \(1,-1\) gives \(\sigma_1(\Gamma,B)\ge c h/L\). Conversely, the linear trial \(a(v)=1-2v/L\) has increments bounded by \(8h/L\) because each edge has length at most \(4h\). Packing and the degree bound in the interval give \(O(L/h)\) edges, hence \(\sigma_1(\Gamma,B)\le Ch/L\); extra level-zero vertices are already in \(B\). This proves the interval case.

For sharpness, consider the flat product cylinder \([0,3]\times\mathbb T^d\), choosing the flat torus large enough that its injectivity radius exceeds \(1\). It satisfies the stipulated geometry with the two product boundary collars. Its first positive continuum Steklov eigenvalue is a fixed positive number. Along any sequence of admissible meshes tending to zero the number of boundary vertices eventually exceeds one, and the comparison gives $\sigma_1(\Gamma,B)\asymp h$. (For example, use compatible boundary grids on the torus and extend the copied grid to maximal interior nets.) Hence no uniform two-sided comparison can hold with any exponent of $h$ other than $1$.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}